\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.34in,vmargin=1.2in,headheight=14pt]{geometry}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={Pauli words at the two mixed questions in quantum cloning}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\C}{\mathbb C}
\newcommand{\Ran}{\operatorname{ran}}
\newcommand{\ox}{\otimes}
\newcommand{\al}{\alpha}
\newcommand{\sg}{\mathcal S}
\newcommand{\ww}{\mathcal W}
\newcommand{\pa}{\mathcal A}
\newcommand{\mc}{\mathcal K}
\title[Pauli words at the mixed questions]{Pauli words at the two mixed questions\\ in quantum cloning}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\keywords{Quantum cloning game, semidefinite programming, free product,
Pauli matrices, positive kernels}
\begin{document}
\begin{abstract}
We study the two matrix multipliers that remain after fixing one
player in the two-copy cloning game and eliminating both endpoint
questions. We restrict the multipliers to words of length at most
$m$ in the fixed player's output Pauli matrices. At every length
we give a finite semidefinite program for the best bound in this
class, allowing coefficients to be chosen separately for every
instance. A realization by finite matrices gives the converse.
At length three the best bound lies strictly between
$0.57631533$ and $0.57631548$. For one choice of decoders in
dimension $2192$, at least one multiplier in every feasible pair
at score $0.575$ has operator-norm distance greater than $1/240$
from its degree-three space.
We give integer certificates for both comparisons.
The bounds decrease to the commuting-operator value.
A signed estimate using an earlier certificate bounds this limit
strictly below $0.574889738306$. The exact finite-dimensional
game value remains open.
\end{abstract}
\maketitle

\section{The comparison and its cost}

The referee holds two qubits $R=R_1R_2$ of a state shared with
Alice and Bob. The players have arbitrary finite systems. Both
receive the same uniform two-bit string, independent of the state.
They apply local channels without communication and each returns
two qubits. In position $j$ the referee pairs $R_j$ with Alice's
output if the bit is zero and Bob's otherwise. Both pairs must pass
the projection onto $(|00\rangle+|11\rangle)/\sqrt2$.
Let $\omega_2$ be the supremum of the probability of this event.
The two positions may be processed jointly. There is no condition
on the referee marginal.

This problem comes from~\cite{CES,NF}. Naig and Fenner proved
\[
  (5+\sqrt{17})/16\le\omega_2\le (11+\sqrt{65})/32 .
\]
For the largest root $\tau$ of $z^3-14z^2+47z-26=0$, the known
interval used here is
\begin{equation}\label{eq:known}
  0.57481515620 < \tau/16\le\omega_2<0.5748897384 .
\end{equation}
The lower bound is due to Xiang and Patel~\cite{Xiang,Patel}.
Peng~\cite{Binary} credits skippyssk with an earlier three-cycle
strategy. The strict upper bound is from~\cite{Proj}.
In Section~\ref{sec:limitcost} we give a small refinement
using the same two coefficient lists, and apply it to the
commuting-operator value as well.

\subsection{Removing the endpoints}
We use the fixed-player method attributed to npnelson
in~\cite{Bell,Fixed} and the two-endpoint dual of
Peng~\cite{Two}. We describe the comparison on the original qubits
to specify which matrix entries count toward the degree.

Adjoining unused registers and extending isometries to unitaries
lets us use a common input space for each player and a unitary
decoder at each question. Only the tested outputs matter. Fix
Alice's decoders on $A$, with $\dim A$ a multiple of four.
Write $P$ for the projection on $RA$ for question $00$.
For the two mixed questions $01,10$, indexed by $x=1,2$
respectively, let $P_x$ be Alice's single test with $R_x$. It
acts trivially on $R_{3-x}$.
On $R$ and a four-dimensional register of Bob let $B$ be the
endpoint test at $11$. Bob's last decoder is absorbed in his input
coordinates. All operators extend by identities on omitted
factors, including any spectator Bob uses.

For $q>5/4$ define
\[
 G_q=(qI-P-B)^{-1},\qquad D(q)=(q-1)^2-1/16.
\]
In endpoint coordinates the two Bell insertions mapping the
unused four-dimensional input into the winning spaces have product
of one adjoint with the other equal to $I/4$, identifying the
two unused registers. This follows by contracting
$\tfrac12\sum_i|i,i\rangle$ in the common referee coordinate.
Thus $PBP=P/16$, $BPB=B/16$, and the Gram matrix of the
two insertions has norm $5/4$. Direct multiplication gives
\begin{equation}\label{eq:inverse}
 qG_q=I+\frac{(q-1)(P+B)+PB+BP}{D(q)} .
\end{equation}

For $u_x\in\Ran P_x$ write
\[
 S=u_1+u_2,\quad n=\norm{u_1}^2+\norm{u_2}^2,\qquad
 L_q=\ip S{G_q S}.
\]
A \emph{multiplier} $Y_x$ is Hermitian on $RA$, has zero partial
trace over $R_{3-x}$, and is used only through its compression by
$P_x$. Consider the comparison
\begin{equation}\label{eq:comp}
 L_q\ \le\ n+\sum_{x=1}^2 \ip{u_x}{Y_x u_x}
 \qquad\text{for all }u_x\in\Ran P_x .
\end{equation}
One can fix Bob's dimension to four when testing this inequality.
Adding spectators tensors the entire inequality by an identity.

\subsection{What is restricted}
Use the Pauli matrices $I,X,Y,Z$, in that order. A letter on
$A$ is the pullback under Alice's decoder of any of the fifteen
nonidentity Pauli products at $00$, or of any of the three
nonidentity Pauli matrices on the tested qubit at either mixed
question. Count a two-qubit product at $00$ as one letter.
A word is an ordered product of letters, with the identity
allowed at length zero.

Let $\mathcal V_{x,m}$ consist of compressions by $P_x$ of
Hermitian matrices of the form
\begin{equation}\label{eq:words}
  \sum_{\abs{w}\le m} C_w\ox A(w),\qquad
  \Tr_{R_{3-x}}C_w=0,
\end{equation}
where $A(w)$ is the word on $A$ and each coefficient is a
complex matrix on $R$. One may take the Hermitian part of any
such sum since reversal preserves the length. The condition
on each coefficient loses nothing if only the sum has zero
partial trace. Apply the projection onto the traceless part in
$R_{3-x}$, which commutes with compression.

Let $\al_m$ be the infimum of $q/4$ for which every finite choice
of Alice's decoders admits~\eqref{eq:comp} with
$P_x Y_x P_x\in\mathcal V_{x,m}$. All coefficients can depend on the
entire choice of Alice's decoders and the dimension.
\begin{theorem}\label{th:main}
  The degree-three threshold satisfies
  \[
               0.57631533 < \al_3 < 0.57631548 .
  \]
  There is a single choice on $A$ of dimension $2192$ such that
  every pair of multipliers satisfying~\eqref{eq:comp} at
  $q=23/10$ obeys
  \[
     \max_{x=1,2}\ \inf_{V\in\mathcal V_{x,3}}
              \norm{P_xY_xP_x-V}_{\rm op}>1/240 .
  \]
  On this same choice, \eqref{eq:comp} fails with degree at most
  three at the lower endpoint of the displayed interval for $\al_3$.
\end{theorem}
The distance statement is nonvacuous. By~\eqref{eq:known} the
unrestricted multipliers exist at $q/4=0.575$, as we verify in
Section~\ref{sec:dual}. Thus the lower certificate distinguishes
two methods of bounding the game. Its test vectors need only
satisfy finitely many of the mixed marginal equations.

\begin{theorem}\label{th:finite}
 For every $m\ge1$ and $q>5/4$, one finite semidefinite program
 tests degree $m$ in~\eqref{eq:comp} for all finite dimensions.
 Whenever the test fails, its moments give a finite choice of
 Alice's decoders for which the comparison is impossible at that
 degree. The sequence $\al_m$ decreases to the value with commuting
 player algebras.
\end{theorem}

The generators here differ from the pairs of setting maps and
output projections used in the polynomial bounds of~\cite{Prices}.
Both methods use a finite realization at a prescribed length.
Here the two mixed questions give different boundary relations,
and the letters of one endpoint shift the sixteen spectral
subspaces of the other. For related results on positive polynomials on free
products of finite abelian groups see~\cite{JKM}. The limiting
argument uses the positive-kernel construction familiar
from~\cite{NPA}. The finite tests, their realization and the limit
are proved below. We make no identification of the commuting value
with the finite-dimensional supremum.

\section{The fixed-player test}\label{sec:dual}

We first record why the unrestricted comparison is exact.
For a vector $u_x$ write $\rho_x=\Tr_{\rm Bob}|u_x\rangle
\langle u_x|$. Consider the condition
\begin{equation}\label{eq:physical}
 \rho_x=\tfrac12 I_{R_{3-x}}\ox\Tr_{R_{3-x}}\rho_x ,
\end{equation}
with factors placed by their register names.

\begin{lemma}\label{lm:fixed}
For fixed finite Alice decoders the following conditions are
equivalent.
\begin{enumerate}
 \item Every strategy using them has score at most $q/4$.
 \item $L_q\le n$ for all $u_x\in\Ran P_x$
 satisfying~\eqref{eq:physical}, allowing a Bob spectator.
 \item There are unrestricted multipliers satisfying~\eqref{eq:comp}.
\end{enumerate}
\end{lemma}
\begin{proof}
Bob's endpoint decoder can be taken to be the identity even
when beginning with channels, by dilation and a common basis
change. For fixed mixed decoders let $\Pi_x$ be the joint
mixed winning projection. Set $T=qI-P-B$, which is positive
definite. Addition $J$ from $\Ran\Pi_1\oplus\Ran\Pi_2$ satisfies
$JJ^*=\Pi_1+\Pi_2$. The score bound is $T\succeq JJ^*$.
This is equivalent to $J^*T^{-1}J\preceq I$ by the norm of
$T^{-1/2}J$.

A vector in $\Ran\Pi_x$ has~\eqref{eq:physical} because
decoding on Bob's side separates a pure Bell pair. Conversely
take a vector satisfying~\eqref{eq:physical}. A Bell pair
on $R_{3-x}$ and a fresh output qubit, times a purification of
the other marginal, has the same density on $RA$. A Bob
isometry takes one purification to the other by the Schmidt
decomposition. Padding permits a unitary in each branch.
Zero vectors need no constraint on the decoder. These choices
are independent at $01$ and $10$, giving the equivalence of the
first two conditions.

For the last equivalence take density matrices on the direct sum
of the two Alice-tested subspaces with Bob's four-dimensional
register. Their spectral decompositions can be put in orthogonal
Bob flags, producing pairs $u_x$ with $n=1$ and preserving every
linear functional here. Thus the attainable lists consisting of
the two traceless parts of $\rho_x$ and $L_q$ form a compact
convex set. Impose zero traceless parts and maximize $L_q$.
The normalized identity on the direct sum satisfies the
constraints since $P_x$ is independent of $R_{3-x}$. Strict
feasibility gives dual attainment by finite-dimensional
semidefinite duality. The dual asks to minimize $\lambda$ with
\[
 L_q\le\lambda n+\sum_x\ip{u_x}{Y_x u_x}
\]
for unrestricted multipliers. In particular $\lambda\le1$ gives
the required comparison. Conversely the compression of any
multiplier has expectation zero under~\eqref{eq:physical}.
\end{proof}

Restricting the multiplier space retains this duality, now imposing
zero expectation only for that space. Simply bounding the length
of the words used to write the two fixed mixed projections does
not bound the length required of their multipliers. Indeed for a
fixed dimension $N$ the spans of the words stabilize by length
$N^2-1$, because equality of two successive spans implies closure
under multiplication by each letter. This observation alone gives
no uniform length.

\section{A finite program}\label{sec:program}

\subsection{Bell labels and words}
Use the additive group $D=\mathbb F_2^2\oplus\mathbb F_2^2$.
Identify its elements with $0,\ldots,15$ in binary, with the
first pair of bits most significant. Write $\sigma_p$ for the
Pauli product labelled by $p$. The commutation sign
$\chi(p,b)$ is $-1$ for distinct nonzero labels on one qubit
and $+1$ otherwise, multiplied over the two positions.
It is a nondegenerate bicharacter.

Use three groups of labels
\[
 D_0=D,\qquad D_1=\mathbb F_2^2\oplus0,\qquad
 D_2=0\oplus\mathbb F_2^2 .
\]
For $p\in D_j$ let $A_{j,p}$ be Alice's pulled-back Pauli, with
identity at $p=0$. On the full system put
\[
 T_{j,p}=\overline{\sigma_p}\ox A_{j,p},\qquad
 U_p=\overline{\sigma_p}\ox\sigma_p^{\rm Bob}.
\]
Each family separately represents its label group by self-adjoint
unitaries. The two Pauli phases in a product cancel. The average
over $D_0$ of $T_{0,p}$ is $P$ and the other two averages are
$P_1,P_2$, by the Pauli expansion of the Bell projection.
Writing $Q_b$ for the joint spectral projections of $U$ gives
\begin{equation}\label{eq:grade}
 U_p=\sum_b\chi(p,b)Q_b,\quad B=Q_0,\quad
 T_{j,p}Q_b=Q_{b+p}T_{j,p}.
\end{equation}
The last relation follows from commutation of the player
operators and the sign on $R$.

Use reduced words in the free product of $D_0,D_1,D_2$. A letter
$(j,p)$ has $p\ne0$. Adjacent letters in one group combine
by addition, deleting a zero. Write $w^*$ for reversal,
$g(w)$ for the sum of its labels in $D$, and $T(w)$ for the
ordered product. The empty word is $e$. The row $(x,w)$ means
$T(w)u_x$. Its normal form drops a last letter in group $x$,
since $P_x u_x=u_x$ is equivalent to $T_{x,p}u_x=u_x$ for all
$p\in D_x$.

\subsection{Coordinates}
Use real variables with the intended meaning
\[
  m_b(x,w,y)=\operatorname{Re}\ip{u_x}{Q_b T(w)u_y},
  \qquad x,y\in\{1,2\},\quad |w|\le m .
\]
Impose the following identifications.
\begin{enumerate}
 \item A first letter $(x,p)$ can be deleted upon changing
 $b$ to $b+p$. A last letter in group $y$ can be deleted
 without change. When $x=y$ and $w=e$, one may add any
 element of $D_x$ to $b$.
 \item Transposition replaces $(x,w,y,b)$ by
 $(y,w^*,x,b+g(w))$.
 \item Exchange of the two slots exchanges the boundaries and
 the two mixed groups, and swaps both pairs of bits in each label.
 Independently one may permute the three nonzero axes in each
 slot throughout the data.
\end{enumerate}
The first two rules follow directly from~\eqref{eq:grade}.
For the third, each permutation is a group automorphism preserving
the bicharacter. Average the coordinates over the slot exchange
and the two groups of permutations. This operation preserves
all tests below and the objective. In using these rules on
unsymmetrized vectors we always take this average.

The normalization and the equations for the two mixed questions
are
\begin{align}
 \sum_{x,b}m_b(x,e,x)&=1,\label{eq:trace}\\
 \sum_b m_b(x,w,x)&=0\quad
       \text{if }g(w)\notin D_x,\quad |w|\le m .\label{eq:zero}
\end{align}
Indeed $T(w)$ is a product on $A$ times a phase times
$\overline{\sigma_{g(w)}}$ on $R$. When $g(w)\notin D_x$
this last matrix has zero partial trace over $R_{3-x}$.
The Hermitian part therefore belongs after compression
to~\eqref{eq:words}. Conversely, Section~\ref{sec:realize}
constructs vectors on which \emph{all} the required complex
expectations vanish from just the real equations~\eqref{eq:zero}.

\subsection{Positive matrices}
Let $\ww_k$ consist of all rows $(x,w)$ in normal form with
$|w|\le k$. For a fixed group $j$, let $D_j\ww_k$ be the list
obtained by prefixing one group element, including zero, and
putting rows in normal form. Retain each distinct row once.
Use the lists
\[
  \begin{cases}
    \ww_k, & m=2k,\\
    \sg_j=D_j\ww_k,\quad j=0,1,2, & m=2k+1.
  \end{cases}
\]
For each list and each $b\in D$ require positive semidefiniteness
of the matrix
\begin{equation}\label{eq:gram}
 H_b((x,w),(y,v))=m_{b+g(w)}(x,w^*v,y).
\end{equation}
For an odd length, two rows both of length $k+1$ have their
first letters in the same group, so the index has length at
most $2k+1$. The matrix is the real Gram matrix of the vectors
$Q_bT(w)u_x$. In particular positivity is necessary.

\subsection{Objective}
Use the four linear functionals
\begin{align*}
 a&=\sum_{x,y,b}m_b(x,e,y),&
 p&=\tfrac1{16}\sum_{x,y,b}\sum_{\ell\in D}m_b(x,\ell,y),\\
 b_0&=\sum_{x,y}m_0(x,e,y),&
 h&=\tfrac1{16}\sum_{x,y}\sum_{\ell\in D}m_0(x,\ell,y).
\end{align*}
Here $x,y$ range over $\{1,2\}$ and $b,\ell$
over $D$. In word position $\ell$ denotes $(0,\ell)$, with
$\ell=0$ denoting $e$. These four numbers are respectively
$\norm S^2$, $\ip S{P S}$, $\ip S{B S}$ and
$\operatorname{Re}\ip S{BP S}$. By~\eqref{eq:inverse} the
quantity to maximize is
\begin{equation}\label{eq:objective}
  F_q=\frac{D(q)a+(q-1)(p+b_0)+2h}{qD(q)}.
\end{equation}
Write $f_m(q)$ for this maximum.

All indices occur in the matrices. For length $2k$ or less,
split the word into two pieces of length at most $k$, reversing
the first piece to make a row. For length $2k+1$ take the central
letter into the right row and use its group list. Row reduction
at the two boundaries is exactly the first identification rule,
with the change of $b$ on the left absorbed in~\eqref{eq:gram}.
By~\eqref{eq:trace} and slot symmetry each boundary has mass
$1/2$. Its four equal masses at labels differing by $D_x$ imply
$m_b(x,e,x)\le1/8$. Diagonal entries of all Gram matrices have this
form. Hence
\begin{equation}\label{eq:entry}
                   |m_b(x,w,y)|\le 1/8
\end{equation}
by two-by-two positivity. This proves compactness. There is a
strictly feasible point. Give each empty diagonal word mass
$1/32$ per label and set all other reduced coordinates to zero.
Two normal rows with the same boundary $x$ have $w^*v$ in $D_x$
only if they are identical, since each represents a distinct
coset $wD_x$. Thus the matrices are $I/32$.

\section{Finite realization and the limit}\label{sec:realize}

\begin{lemma}\label{lm:finite}
Any feasible table of length $m\ge1$ has a realization with
Alice dimension at most sixteen times the largest list size.
The realizing vectors have mass one in~\eqref{eq:trace}, realize
the four functionals, and have zero expectation for both
spaces~\eqref{eq:words} after compression.
\end{lemma}
\begin{proof}
Write $d$ for the largest list size. For each $b$ use an independent
space $\mc_b=\C^d$. Realize the Gram matrices by real vectors
$\xi_{b,x,w}$ in these spaces. At odd length, first realize the
common part $\ww_k$ once in each space. Every list can be realized
there with exactly these vectors on the common part, since two
realizations of the common Gram matrix are related by an isometry
on their spans, extendible to an orthogonal transformation.
The additional rows in distinct lists have distinct first groups,
so there are no further identifications to make.

For group $j$ use $\sg_j=D_j\ww_k$ if $m=2k+1$.
If $m=2k$, use instead $\sg_j=D_j\ww_{k-1}\subseteq\ww_k$.
This list is closed under prefixing by $D_j$ and reducing.
For each $\ell\in D_j$ prescribe the action
\begin{equation}\label{eq:transport}
 \xi_{b,x,w}\ \longmapsto\ \xi_{b+\ell,x,\ell w}
                  \qquad ((x,w)\in\sg_j).
\end{equation}
Here $\ell w$ is prefixing in group $j$ with normal reduction.
Before dropping any terminal boundary letter, the row product
in~\eqref{eq:gram} is unchanged because the two prefixes cancel.
The shift in $b$ cancels the shift of the first grade.
Dropping a boundary letter now uses exactly the boundary
identification, including its change of index when it is on the
left. Thus~\eqref{eq:transport} is an isometry of the spans,
also for singular Grams. Its inverse uses the same $\ell$.
Composition on these spans is the group law by row reduction.

For fixed $j$, on each coset of $D_j$ the complementary spaces
have the same dimension. Choose an orthonormal basis of each and
transport it by the identity on basis indices. This extends the
actions to unitary representations $T_{j,\ell}$ on
$\mc=\bigoplus_b\mc_b$. There are no constraints between the
three groups. Let $Q_b$ be the summand projections and
$U_p=\sum_b\chi(p,b)Q_b$. Then~\eqref{eq:grade} holds and
\[
            u_x=\sum_b \xi_{b,x,e}
\]
is fixed by group $x$. By induction from the last letter,
$Q_bT(w)u_x=\xi_{b,x,w}$ for every row used in the matrices.
In the even case, each step acts on a row of length at most
$k-1$. In the odd case the last prefix may act on a row of
length $k$. The splitting argument after~\eqref{eq:objective}
therefore realizes all the coordinates. Choosing real bases
throughout makes their unaveraged inner products real.

It remains to obtain actual qubit operators. Adjoin a copy
$R'$ of $R$ and set, on $R'\ox\mc$,
\begin{equation}\label{eq:remove}
        \widetilde A_{j,p}=\sigma_p\ox T_{j,p},\qquad
        \widetilde B_p=\sigma_p\ox U_p .
\end{equation}
Each family now satisfies the Pauli multiplication law, including
its complex phases. The two families belonging to opposite
players commute because their two commutation signs cancel.
The representation of Bob's $4$ by $4$ matrix algebra splits off
a factor $\C^4$, leaving a multiplicity space of dimension
$16d$. Alice's operators act on that space. This uses only the
matrix units. Their off-diagonal entries identify the ranges
of the diagonal projections. The same argument for
each Alice family identifies it with a unitary change of
coordinates of the appropriate qubit or qubits. The remaining
multiplicity allows an unused qubit in the mixed questions.

Take the vectors $\Phi_4\ox u_x$ with
$\Phi_4=\tfrac12\sum_{i=0}^3|i,i\rangle_{RR'}$.
On their whole subspace $\Phi_4\ox\mc$ the dressed operators
induce exactly the previous $T_{j,p},U_p$, since
$\overline{\sigma_p}\ox\sigma_p$ fixes $\Phi_4$.
Consequently the vectors are in Alice's tested ranges and
give the claimed functionals.

For a word $w$, the product of the new Alice letters
on $R'$ is a phase times $\sigma_{g(w)}$. Contracting with
$\Phi_4$ against a referee coefficient $\overline{\sigma_r}$
gives zero unless $r=g(w)$, by Pauli orthogonality.
In~\eqref{eq:words} all allowed $r$ lie outside $D_x$.
In the matching case the remaining expectation is a phase
times $\sum_b m_b(x,w,x)$, which vanishes by~\eqref{eq:zero}.
This proves the assertion for arbitrary matrix coefficients
by linearity, including coefficients chosen after the construction.
\end{proof}

\begin{proposition}\label{pr:exact}
 At $q>5/4$, comparison~\eqref{eq:comp} holds in every finite
 instance at degree $m$ if and only if $f_m(q)\le1$.
 In this event a common choice of coefficients suffices.
\end{proposition}
\begin{proof}
If $f_m(q)>1$, apply Lemma~\ref{lm:finite} to a maximizing
table. The multiplier expectation is zero for every choice,
while $L_q>1=n$.

For the converse use semidefinite duality with the strictly
feasible point of Section~\ref{sec:program}. In the space with
the identifications already imposed, the dual gives an identity
expressing $F_q$ as $f_m(q)$ times the trace functional, plus
a real linear combination of the left sides of~\eqref{eq:zero},
minus positive semidefinite forms paired against the Gram
matrices. Evaluate it on the averaged table of arbitrary
Alice-supported $u_1,u_2$. Normalization is unnecessary by
homogeneity. The zero equations are not imposed on this table.
Each of their left sides is an average of real parts of
expectations of $T(w)$ in a single branch with $g(w)\notin D_x$.
An axis permutation just chooses a different word. A slot
exchange also changes which branch is used. The Hermitian parts
of all these operators have the form~\eqref{eq:words}, with
coefficients fixed by the dual. Dropping the subtracted forms
proves~\eqref{eq:comp}.
\end{proof}

\subsection{Commuting player algebras}
Use a Hilbert space for the players with commuting unital
$*$-algebras of bounded operators. Each player's output Pauli
families have the stated matrix algebra relations in that
player's algebra. The referee is a separate factor. This is
equivalent to using local unitary decoders with finite extra
registers and entries in the corresponding algebra. To transfer
a represented $d$-dimensional output to a fresh register, the
swap built from its matrix units and the transposed matrix units
on the new register is a unitary. Conversely a decoder pulls the
matrix units back. We may take the von Neumann closures.
Denote the supremum in this model by $\omega_{\rm c}$.

For each $q>5/4$, the sequence $f_m(q)$ is nonincreasing.
Indeed a feasible longer table is realized by
Lemma~\ref{lm:finite}, so it restricts to a feasible shorter
table. Its limit is the supremum of $L_q$ on normalized pairs
accepted in the two mixed questions in the commuting model.
One inequality follows by taking the tables of such pairs.
In a mixed winning vector the tested Bob output is in a pure
Bell pair with $R_{3-x}$. Factoring out this matrix algebra, or
swapping the output to a new register, shows~\eqref{eq:zero}
for every length.

For the other inequality, take a coordinatewise convergent
subsequence of maximizers as $m$ increases, using~\eqref{eq:entry}
and countability. All finite Gram matrices on normal rows are
positive in the limit. For each $b$ quotient the finite linear
combinations of row symbols by the null space of this Gram
form and complete, using complex scalars. Prefixing gives
unitaries by~\eqref{eq:transport} on the orthogonal sum of the
sixteen spaces. Formula~\eqref{eq:remove} again gives commuting
Pauli families and two vectors in Alice's ranges. The vanishing
argument now holds at every length.

To realize the missing Bob tests, let $\pa$ be the algebra
generated by Alice's operators after~\eqref{eq:remove}.
At a given mixed question write the new vector as
$\sum_{i=0}^1 |i\rangle_{R_{3-x}} z_i$. All complex coefficients
with zero partial trace were tested. Applying them to the
off-diagonal matrix units and the difference of the two diagonal
units gives
\begin{equation}\label{eq:cyclic}
 \ip{z_i}{C z_j}=\delta_{ij}\ip{z_0}{C z_0}
          \qquad(C\in\mathcal B(R_x)\ox\pa).
\end{equation}
The cyclic subspaces generated by $z_0,z_1$ for this algebra
are orthogonal, and $Cz_1\mapsto Cz_0$ is isometric by using
$C^*C$ in~\eqref{eq:cyclic}. It intertwines the two restrictions,
and both closed subspaces reduce the algebra. On adjoining
a Bob flag, interchange the second subspace at flag zero with
the first at flag one by this isometry and its adjoint. Act as
identity on the complement. The resulting unitary commutes with
the full matrix algebra on $R_x$, so acts trivially on it, and
it commutes with Alice. At flag zero it takes the vector into
a Bell pair on the unfinished slot times $\sqrt2 z_0$.
This works for the zero vector as well. Use this construction
separately for the two questions. Bob may use the algebra
generated by these entries and his existing endpoint operators,
all in Alice's commutant. This realizes the limiting objective.

Finally the first Schur argument in Lemma~\ref{lm:fixed} applies
unchanged to commuting operators. If $q<4\omega_{\rm c}$ and
$q>5/4$, a commuting strategy gives $L_q>1$ at mass one. If
$q>4\omega_{\rm c}$, choose $4\omega_{\rm c}<q'<q$.
For every physical commuting pair, $L_{q'}\le n$. Since
$P+B\succeq0$, the spectral theorem gives
$G_q\preceq(q'/q)G_{q'}$. The limiting objective is therefore
strictly below one at $q$, so some finite length works.
This proves Theorem~\ref{th:finite}.

\section{The degree-three certificates}\label{sec:cert}

Here we detail a rational certificate on each side of the
threshold. The files and verification commands are specified
below. The approximate solutions used to find the integers are
unnecessary for the checks.

\subsection{Lists and reductions}
At $m=3$, $\ww_1$ has $2(1+15+3)=38$ rows. For group zero
there are four possible suffixes per boundary, the empty suffix
and three letters from the opposite mixed group. Each permits
sixteen prefixes. For group one, boundary one has nineteen
suffixes, only the empty one losing the three nonzero prefixes.
Boundary two has sixteen suffixes, each permitting four prefixes.
Group two has the same total. Thus
\begin{equation}\label{eq:sizes}
      |\sg_0|=128,\qquad |\sg_1|=|\sg_2|=73+64=137.
\end{equation}
The dimension in Lemma~\ref{lm:finite} is $16\cdot137=2192$.
For a given group $j$, translation by a group element in
\eqref{eq:transport} permutes the rows of $\sg_j$.
By the entry calculation for that translation, the matrices
for $b$ and $b+\ell$ agree up to permutation, even before
testing positivity. Axis permutations and slot exchange now
leave just three cases
\[
                  (j,b)=(0,0),\ (1,0),\ (1,1).
\]
Indeed after translation in $D_1$ only the low pair of bits
can remain, and every nonzero low label is equivalent to $1$.

Order the rows of $\sg_j$ first by boundary $x=1,2$.
Use the empty suffix first and then all one-letter suffixes
in groups other than $x,j$, sorted by $16i+p$ for a letter
$(i,p)$. For each suffix list it without prefix, then with each
nonzero prefix in group $j$ in increasing label order. Omit
the nonzero prefixes for the empty suffix if $x=j$.

For clarity we specify the coordinate names in the files.
After the boundary reductions of Section~\ref{sec:program},
clear the bits in $D_x$ from $b$ for an empty diagonal word.
Consider both orientations, with the label change for
transposition. In each orientation put the left boundary at one
by a slot exchange if necessary. In each slot rename the nonzero
axes $1,2,3$ by order of first occurrence in the word and then
$b$. Keep the lexicographically first triple $(y,w,b)$, comparing
words lexicographically as lists of letter codes.
Taking the union of the keys of the three matrices gives
$1355$ coordinates. The distinct forms in~\eqref{eq:zero} number
$51$. To list them one may use the reduced keys with $y=1$
and a nonzero low pair of bits in $g(w)$, summing over all
sixteen $b$ and removing duplicate forms. Deleting first and
last group-one letters preserves the low label and only
permutes summands.

\subsection{Lower certificate}
The array \texttt{values} in \texttt{bell3.json} gives the key
and an integer for each coordinate. Divide by $10^{17}$.
The trace equals one, all $51$ forms vanish, and the numerators
of the three Gram matrices are positive definite. The following
calculation uses small integers relative to taking exact
determinants. At each step write the current matrix as
\[
             \begin{pmatrix}a&v^\top\\v&W\end{pmatrix},
              \qquad W\text{ of size }l .
\]
Check $a>0$ and continue on
\[
              W-\lfloor vv^\top/a\rfloor-lI
\]
with entrywise floor. This is a lower bound for the Schur
complement because the symmetric matrix of fractional parts
has operator norm at most $l$. Positive pivots suffice by
backward induction. In the order above the minimum pivots are
\[
          1175390577,\qquad 826581138,\qquad 693563574 .
\]
The four functionals, with common denominator $8\cdot10^{17}$,
have numerators
\begin{equation}\label{eq:numerators}
 \begin{aligned}
       n_a&= 1140817420836633296, &
       n_p&= 371304485389708481,\\
       n_{b_0}&= 370968107673779120, &
       n_h&= 92775872579734802 .
 \end{aligned}
\end{equation}
Write $l_*=57631533/10^8$ and $u_*=57631548/10^8$.
Substituting the four fractions in~\eqref{eq:objective} gives
\begin{equation}\label{eq:excess}
   F_{4l_*}-1>3\cdot10^{-8},\qquad
   F_{23/10}-1=\frac{629323427681208727}{149730000000000000000}
             >\frac1{240}.
\end{equation}
By Lemma~\ref{lm:finite}, one choice of Alice's decoders realizes
both inequalities and annihilates every allowable degree-three
multiplier. Continuity at $4l_*$ and decrease of the inverse as
$q$ increases imply $\al_3>l_*$.

Suppose now that~\eqref{eq:comp} holds at $q=23/10$ on this
choice. For any $V_x\in\mathcal V_{x,3}$ we have
\[
 F_{23/10}-1
 \le\sum_x\ip{u_x}{(P_xY_xP_x-V_x)u_x}
 \le\max_x\norm{P_xY_xP_x-V_x}_{\rm op}
\]
by the unit total mass. Taking best approximations in the
finite-dimensional spaces proves the distance assertion.

\subsection{Upper certificate}
Write $t$ for the trace form, $Z_i$ for the $51$ forms, and
$H_j$ here for the three matrices in file order.
The \texttt{weights} field gives an integer trace weight followed
by pairs of a sparse form and an integer multiplier. Divide
these integers by $10^{17}$ to obtain $c_0$ and $c_i$, respectively.
The \texttt{factors} field gives matrices of sizes $128$ by $48$,
$137$ by $70$, $137$ by $95$. Divide by $10^{14}$ to obtain $W_j$.
Expand the linear form
\begin{equation}\label{eq:residual}
 R=F_{4u_*}+\sum_{j=1}^3\Tr(W_j^\top H_j W_j)
                      -c_0 t-\sum_{i=1}^{51}c_i Z_i .
\end{equation}
Using one entry for each of the $1355$ keys, the check gives
\[
 c_0=\frac{24999991728204743}{25000000000000000},\qquad
 \norm R_1<1.077\cdot10^{-6},
\]
where the norm is the sum of the absolute coefficients.
For every feasible table~\eqref{eq:entry} and the positive
matrices give
\[
        F_{4u_*}\le c_0+\norm R_1/8 < 1-1.96\cdot10^{-7}.
\]
The maximum is continuous for $q>5/4$ by compactness and
\eqref{eq:objective}. Therefore Proposition~\ref{pr:exact}
gives $\al_3<u_*$. This completes the proof of
Theorem~\ref{th:main}.

\subsection{Reproduction and scope}
The certificate and programs are available in~\cite{Data}.
In the checks directory run
\begin{verbatim}
python3 -IB bell3.py
node bell3_cross.mjs --translations
\end{verbatim}
The Python program uses integer elimination and rational arithmetic.
The second program builds an orbit dictionary by applying every
permutation, slot exchange and reversal. It verifies positivity
by approximating a square root factor for each integer matrix
after subtracting $10^6 I$. With integer factor $C$ at scale
$10^{10}$, it checks that $10^{20}H-C C^\top$ has strictly
positive row margins, where $H$ here denotes the integer matrix.
The translation option checks
$1{,}133{,}376$ identities under the generators of the groups
on the row lists. The program also expands the inverse and squared terms independently,
using integer arithmetic throughout the numerical comparisons.

The accompanying Lean file checks the two-projection inverse
given the projection relations and the final scalar comparisons
given the integer totals. The Gram construction, the verification
of the full tables and the limiting argument are outside that
formalization. The method gives a finite test at each length.
It neither bounds the length needed at the cubic score nor shows
that the commuting supremum is approached by finite strategies.

\section{A bound for the limit}\label{sec:limitcost}

We now give an upper bound for the limit in
Theorem~\ref{th:finite}. It uses the signed identity in the
shifted-square proof~\cite{Proj}, with the same integer inputs.
The adjustment in the finite-dimensional bound is less than
$10^{-10}$. It also yields a threshold at which some finite length suffices.

\begin{theorem}\label{th:limitcost}
 For the unrestricted and commuting games,
 \[
       \omega_2\le\omega_{\rm c}\le U<0.574889738306,
 \]
 where $U$ is the rational number in~\eqref{eq:U} for the
 differentiated rotations. Both versions of the integer
 comparison give $\omega_{\rm c}<0.57488973831$.
 In particular, at score $23/40$ the least sufficient length
 in~\eqref{eq:words} exists and is at least four.
\end{theorem}

\subsection{Why the signed identity applies}
We detail the transfer to commuting operations, following the
argument for an earlier bound in~\cite[Section~4]{Prices}.
Let $\Lambda=4\omega_{\rm c}$. For any commuting strategy write
$\Pi_i$, $0\le i\le3$, for the four joint projections in binary
order, and $J$ for addition on the direct sum of their ranges.
Then $J^*J\preceq\Lambda I$. Along a maximizing sequence take
unit tuples $g=(g_i)$ in these sums with
$\norm{S}^2\to\Lambda$, now writing $S=Jg$. Then
\[
 \sum_i\norm{\Pi_i S-\Lambda g_i}^2
  =\norm{(J^*J-\Lambda I)g}^2
  \le\Lambda(\Lambda-\norm S^2).
\]
This supplies both orientations of the eigenvector equations
of~\cite[Section~3]{Proj} against every bounded word. Use the
same averages over rotations, exchange of the players with
bit complementation, and exchange of the two slots. Pass to a
subsequence on which the finitely many scalar averages in the
calculation converge.

All Bell overlap estimates in~\cite[Sections~2 and 3]{Proj}
apply in this model. When two different recipients are compared,
the matrix units of their two output registers commute, so their
joint algebra splits off the two matrix factors. The same
contraction of Bell vectors therefore gives $1/2$ per retained
slot. In the three-question inequality~\cite[Lemma~2.2]{Three}
the remaining steps use only these contractions, the commutation
of operators on different players and different referee slots,
and an identity of squared norms. They apply here without a
dimension restriction. Consequently the mass lemma
of~\cite[Section~2]{Proj} holds. Its hypothesis
$4(\Lambda-1)\ge5197/1000$ follows from~\eqref{eq:known}.
For the limiting squared masses $a$ per endpoint and $b$ per
mixed question we have
\begin{equation}\label{eq:band}
       7/32\le a\le b,\qquad a+b=1/2 .
\end{equation}

For completeness, the variations in that proof take
$g_i$ to $\exp(tK_i)(g_i+t z_i)$, with $z_i$ in the original
accepted space. The generators are local skew-adjoint words
or sums of such operators on opposite players. For an arbitrary
local Bob word $K_i$ the flag version uses instead
$\left(\begin{smallmatrix}0&-K_i^*\\K_i&0\end{smallmatrix}\right)$
and $(g_i,tz_i)$ on the enlarged space. The referee factors in
the generators reduce to scalars. The exponentials are thus
available in the player algebras after norm closure and finite
amplification. They carry the accepted spaces to those for the
modified decoders, since the actions on opposite players commute.
All word and increment norms are bounded uniformly along the
sequence. For each path the averaged inequality
$\Lambda\sum_i\norm{g_i(t)}^2-\norm{\sum_i g_i(t)}^2\ge0$
has the Taylor estimate
\[
           d_n+t l_n+t^2 Q_n\ge-C|t|^3
\]
near zero, with $C$ independent of the sequence index $n$.
Here $d_n\to0$. Passing to the limit in the polynomial
at each fixed $t$ gives $t l+t^2 Q\ge-C|t|^3$.
Using both signs and then taking $t$ to zero gives
$l=0$ followed by $Q\ge0$. These are the first and second
variation conditions used in the certificate.

The remaining word equalities use Pauli multiplication,
commutation between players and simultaneous rotations.
Translations are positive matrix comparisons on finite Gram
matrices. Thus the expansions and integer eliminations in
\cite[Sections~4, 5 and 7]{Proj} apply with the same
coefficients, including the trial value
$\kappa=2.2995589536$. Their original strict comparison gives
$\Lambda<\kappa$. In particular the second variation sum
at $23013/10000$ is nonnegative since it is at least
$(23013/10000-\Lambda)$ times a sum of squared norms.

\subsection{Using the equation below the trial value}
Let $d_0,d_1$ be the
diagonal coefficients in~\cite[Sections~5 and 7]{Proj}.
Denote the five absolute sums there, in the same order of
boundary pairs, by $R=(R_{00},R_{01},R_{03},R_{11},R_{12})$.
Put
\[
   W_c(a,b)=\left(a,\frac{ca+b/c}{4},\frac a4,b,\frac b2\right)
                \qquad(c>0).
\]
Every moment in a class has absolute value at most the
corresponding entry. For $01$ use Cauchy--Schwarz in the
averages to obtain $\sqrt{ab}/2$, then
$2\sqrt{ab}\le ca+b/c$. The other four entries are exactly
the overlap estimates recalled above.

Divide the signed identity of~\cite[Proposition~3.3]{Proj}
by $10^{60}$. Dropping the nonnegative remainder of the
translated squares and the nonnegative variation sum gives
\begin{equation}\label{eq:price}
  \Lambda\le
  \frac{d_0a+d_1b+R\cdot W_c(a,b)}{10^{60}}
            +(\kappa-\Lambda)v .
\end{equation}
Here $v$ is $16/10^{20}$ times the sum of each signed
one-sided weight times its moment. Indeed the trial expression
on the left of the identity is $(\Lambda-\kappa)v$ after
division. The two extra mass multipliers in the data are zero.
Collect $16$ times the absolute weights by class \emph{before}
evaluating any moment. The resulting list $H$ from the $489$
terms in \texttt{projection.json.gz} is
\[
 \begin{aligned}
 H_{00}&=3569663249601372784,  & H_{01}&=20010185625784369920,\\
 H_{03}&=4925052638176379168,  & H_{11}&=1482790456990484016,\\
 H_{12}&=2535645678922324720 .
 \end{aligned}
\]
Using~\eqref{eq:band} gives
\[
 |v|\le H\cdot W_1(a,b)/10^{20}<11/250.
\]
The right-hand side of the first inequality at $a=7/32,1/4$
respectively is less than $0.043251,0.043892$.

For the residual in~\eqref{eq:price} use $c=17/15$ and set
\[
 T(a)=\frac{d_0a+d_1b+R\cdot W_{17/15}(a,b)}{10^{60}},
       \qquad b=1/2-a.
\]
This choice nearly minimizes the bound on the class $01$
at $a=7/32$. Since $T$ is affine, the two endpoint evaluations
suffice. The entries below are $\lfloor10^{15}(\kappa-T(a))\rfloor$.
\[
 \begin{array}{lrr}
 \toprule
 \text{rotation identities}& a=7/32 & a=1/4\\
 \midrule
 \text{differentiated}&394706&1206252\\
 \text{finite}&377140&1189286\\
 \bottomrule
 \end{array}
\]
In particular both maxima occur at $7/32$.
Since $\kappa-\Lambda>0$, we obtain
\begin{equation}\label{eq:U}
 \frac{\Lambda}{4}\le
     U=\frac{T(7/32)+(11/250)\kappa}{4(1+11/250)}.
\end{equation}
In the same order the resulting bounds are
\[
  0.57488973830548211470\ldots
            \quad\text{and}\quad 0.57488973830968855876\ldots .
\]
The last assertion of Theorem~\ref{th:limitcost} now follows
from Theorems~\ref{th:main} and~\ref{th:finite}.

\subsection{Checking the comparison}
Run \texttt{signed\_trial.py}~\cite{Trial} to verify the weights,
endpoint values and gap to the cubic score from both tables.
To check fresh expansions~\cite{Inputs}, add
\texttt{--logs primary.log finite.log}.
On the three-cycle strategy, \texttt{trial\_moments.py} evaluates
both insertions of all $489$ terms over the cubic field.
Omitting the adjoint sign changes $19$ reverse insertions.
A factor $1/4$ at boundary $12$ fails on seven terms.

Lean proves the bound given the signed inequality, coefficient
totals and moment estimates. Constructing limit moments and
expanding the integer data remain outside Lean.

\section*{Acknowledgments}
The method builds on npnelson's argument as reported by
Liuning Peng and on Peng's two-endpoint dual.
The author used AI for proof development, optimization,
formalization and writing. Independent AI-assisted reviews
checked the realization, integer tables, commuting argument
and both insertion orders.

\end{document}